\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1.08in,vmargin=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem,needspace}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Jingyang Yu},pdfdisplaydoctitle=true,pdftitle={A fixed Diophantine verifier for native binary bitwise inclusion},pdfsubject={Diophantine complexity, finite arithmetic, and witness bounds}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\DD}{\mathsf D}
\newcommand{\NP}{\mathsf{NP}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=5pt}
\title{A fixed Diophantine verifier for\\native binary bitwise inclusion}
\author{Jingyang Yu\\[2pt]
  \small University of Toronto}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Leonard Adleman and Kenneth Manders conjectured that the bounded Diophantine complexity class $\mathsf{D}$ equals $\mathsf{NP}$. We give a proof for binary numerical languages by applying the bitwise-inclusion criterion of Jones and Matiyasevich. For nonnegative integers $a,b$, we construct a single integer polynomial $P(a,b,\mathbf{w})$ whose zeros certify that every set bit of $a$ is set in $b$. Its arity is independent of the input width $n$. Every true inclusion has a witness of total bit length polynomial in $n$. A false inclusion has no integer root. We encode sets of bit positions as modular idempotents and recover their binary weights from a residue. To certify the modulus and the multiplier used in this recovery, we represent the packed output of a fixed first-order formula with majority by a Diophantine equation. Applying the inclusion test to the bit masks of a packed accepting computation gives the class equality.
\end{abstract}

\section{Introduction}\label{sec:intro}
In their study of Diophantine complexity, Adleman and Manders asked whether polynomially bounded roots of a fixed equation suffice to express every language in $\NP$ \cite{am,lipmaa}. Jones and Matiyasevich reduced the question to a relation on two integers \cite[Section~5]{jm}. Write $a\preceq b$ if every set bit of $a$ is set in $b$. We construct the bounded Diophantine representation of this relation. The class equality also appears in work on zero-knowledge arguments \cite[Section~2.3 of the full version]{cpp} and in questions about spectra of finite structures \cite[Chap.~8]{kojelis}.

A bit scan decides $a\preceq b$ in linear time. Encoding the same test in a single polynomial equation poses a different problem. The polynomial has two input slots, one for each integer, and a fixed number of witness slots for words of arbitrary length. Introducing a separate binary variable for each position would make the arity grow with the input. We instead recover all positions from a pair of modular residues.

Write $\ell(0)=1$ and $\ell(x)=1+\lfloor\log_2|x|\rfloor$ for $x\ne0$. We count a fixed additional bit for the sign of an integer witness and add the lengths across a witness tuple. We number bits starting at zero. The width $n$ in the following statement is a bound for analysis. The two native integers $a,b$ are the inputs to the polynomial.

\begin{theorem}[Native bitwise inclusion]\label{thm:main}
There are integers $r,C\ge1$ and a polynomial
$\mathcal P\in\ZZ[A,B,W_1,\ldots,W_r]$ with the following properties for all $n\ge1$ and $0\le a,b<2^n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $a\preceq b$, there is a tuple $w\in\ZZ^r$ of total bit length at most $(n+2)^C$ such that $\mathcal P(a,b,w)=0$.
\item If $a\not\preceq b$, then $\mathcal P(a,b,w)\ne0$ for every $w\in\ZZ^r$.
\end{enumerate}
\end{theorem}

We use numerical languages $L\subseteq\mathbb N$ on binary inputs. In the bounded Diophantine class $\DD$, there are a fixed arity $s$, a polynomial $q\in\mathbb N[X]$, and an integer polynomial $F$ such that, for every $x$,
\[
 x\in L \quad\Longleftrightarrow\quad
 \exists w\in\mathbb N^s\quad
 \sum_{i=1}^s\ell(w_i)\le q(\ell(x))\quad\text{and}\quad F(x,w)=0 .
\]
The same convention applies to a fixed tuple of inputs, using its total bit length \cite{am,pollett,lipmaa}. A false input may have longer roots of $F$. Theorem~\ref{thm:main}(ii) excludes roots of every length.

\Needspace{5\baselineskip}
For $\NP$ we retain the same fixed arity and polynomial certificate budget, and replace $F(x,w)=0$ by acceptance of $(x,w)$ by a deterministic polynomial-time verifier. Each natural is encoded in binary, least significant bit first, and followed by a delimiter. Zero has an empty payload on the tape and costs one bit in the witness budget. The verifier halts on all tapes within a polynomial in the tape length. An arbitrary binary certificate, including its leading zeroes, fits in one field by adjoining one high sentinel bit. Section~\ref{sec:arithmetic} records the comparison of witness bounds.

\Needspace{7\baselineskip}
\begin{corollary}[Diophantine complexity]\label{cor:classes}
For binary numerical languages, $\DD=\NP$.
\end{corollary}
\begin{proof}
To apply the sufficient direction of the bitwise-inclusion criterion \cite[Section~5]{jm}, we give the transfer for the verifier convention above. Fix a verifier $V$ and certificate budget $q$ for $L\in\NP$. Encode its finite control and stacks by natural registers. Pack each register's values along a computation into the successive digits of one integer in a power-of-two radix. The checker for this fixed machine has a fixed number of register words. Equations and bit-inclusion tests on the words enforce the initial tape, the transitions and an accepting final configuration. For example, if $A$ and $B$ pack the old and new values of a register, then
\[
            A+Q^t x_{\mathrm{last}}=QB+x_{\mathrm{first}}
\]
links $t$ successive steps at radix $Q$. For the branch tests, let $I=\sum_{k=0}^{t-1}Q^k$. Choose one marker word $L_i\preceq I$ per branch and impose $\sum_i L_i=I$. With $Q$ larger than the number of branches, each digit position selects exactly one branch. For its marker $L$, the part $A$ of a register word $R$ on the selected positions is specified by
\[
 A\preceq R,\qquad A\preceq(Q-1)L,\qquad
 R\preceq(Q-1)(I-L)+A .
\]
At an unselected position these masks force the digit of $A$ to zero. At a selected position the first and third masks force its digit to equal that of $R$. A branch can therefore check an affine register equality simultaneously at its selected positions by using the selected words and replacing a constant $c$ by $cL$. Digit masks bound the register values. Reserving a fixed number of guard bits for the coefficients keeps the affine sums below $Q$ in each position. Reading the radix digits gives a run from the supplied tape to acceptance. A polynomial-time run has polynomially many positions and uses polynomially many bits per position, so its packed words have polynomial length.

Inside the same system enforce $\sum_i\ell(w_i)\le q(\ell(x))$ using exact binary lengths and a natural slack. Replace each bit-inclusion test by a fresh copy of the polynomial of Theorem~\ref{thm:main}. Represent each signed witness by a difference of naturals. Its positive and negative parts have combined bit length equal to the signed cost, including at zero. Take the sum of squares of the polynomial differences. Every zero now decodes to a computation that accepts an original certificate within budget. Conversely, on an accepting run, each test has short witnesses by Theorem~\ref{thm:main}(i). Adding their lengths, the packed words, and the witnesses for the input framing and length checks gives a polynomial total bound. This proves $L\in\DD$.

For $L\in\DD$, use its original tuple and cutoff as the $\NP$ certificate and cutoff. Evaluate the fixed polynomial $F(x,w)$ and accept precisely when the result is zero. Its fixed degree bounds every intermediate binary length by a constant multiple of the input and witness lengths plus a constant. Binary addition and multiplication therefore give a polynomial-time verifier.
\end{proof}

\paragraph{The printed halving mask.}
Jones and Matiyasevich give a one-mask numerical characterization in \cite[Section~5, eq.~(53), p.~827]{jm} (see also \cite[Section~4.3]{lipmaa}). There is a local error in the implication from (49) to (50) on that page. Write $Q$ for the radix, $I$ for all time markers, $L$ for active markers, $R$ for a packed register and $J$ for the selected half-register. At $(Q,I,L,R,J)=(64,65,64,128,0)$, the first two masks have zero left sides. The third, as printed, holds because
\[
   (Q-1)(I-L)+2J+I=63+65=128=R.
\]
Equation (50) requires $J=64$ in the active position. Replacing the last $I$ by $L$ restores the floor-half selector at every active position and forces zero elsewhere. Corollary~\ref{cor:classes} uses as many masks as the fixed verifier requires and establishes the transfer directly.

\paragraph{Proof outline.}
Section~\ref{sec:residues} assigns to each width $n$ a modulus $D$ and a multiplier $J_n$. The idempotents $S^2=S\pmod D$ select bit positions independently. Taking a least residue of $SJ_n$ and rounding recovers the integer whose bits were selected. The remaining task is to produce the \emph{correct} $D,J_n$ with fixed arity. Uniform threshold arithmetic supplies fixed formulas for their individual bits, in Lemma~\ref{lem:width-formulas}.

Theorem~\ref{thm:unarycompiler} in Section~\ref{sec:unarycompiler} is the main encoding step. A first-order formula on a finite arithmetic universe of size $U$ describes a word one bit at a time. To obtain the entire integer, we represent its truth values on roots of unity, implement each quantifier by averaging a coordinate, and attach the weight $2^i$ to position $i$ by Fourier orthogonality. Lemma~\ref{lem:mean-extract} evaluates each average by extracting a signed coefficient from a single integer. Section~\ref{sec:arithmetic} assembles the graphs, proves Theorem~\ref{thm:main}, and accounts for the witness costs. Appendix~\ref{sec:exact-power} gives the globally sound integer-power graph used in the extractions. Its Pell-index cutoff is certified inside the equation. Appendix~\ref{sec:lean} identifies the formal counterparts of the main statements.

\section{Reading a binary word from a modular idempotent}\label{sec:residues}

Fix a width \(n\ge1\). Put \(m=2^{n+2}\) and \(e=4n+10\). For
\(0\le i<n\), let \(p_i\) be the \((i+1)\)-st odd prime, in increasing
order, and define
\begin{equation}\label{eq:width-words}
 d_i=p_i^e,\qquad D=\prod_{i<n}d_i,\qquad
 c_i=\left\lfloor\frac{d_i2^i}{m}\right\rfloor,\qquad
 J_n=\sum_{i<n} c_i\,\frac{D}{d_i}.
\end{equation}
The prime powers are pairwise coprime. The two integers \(D,J_n\) depend
only on the width. An idempotent modulo \(D\) selects a subset of its
prime-power factors. The choice of \(c_i\) arranges that the contribution
of a selected factor to \(mJ_n/D\) approximates the binary weight \(2^i\)
from below.

\begin{lemma}[Readout of an idempotent]\label{lem:read}
Suppose \(D\mid S(S-1)\). Write \(s_i\) for the least nonnegative
residue of \(S\) modulo \(d_i\), and \(N_S\) for the least nonnegative
residue of \(SJ_n\) modulo \(D\). Then \(s_i\in\{0,1\}\) and
\[
                    \left\lceil\frac{mN_S}{D}\right\rceil
                       =\sum_{i<n}s_i2^i .
\]
\end{lemma}
\begin{proof}
Since consecutive integers are coprime, \(d_i\) divides either \(S\) or
\(S-1\). Reduction modulo each \(d_i\) gives
\[
 SJ_n\equiv\sum_{i<n}s_ic_iD/d_i\pmod D.
\]
The sum on the right is nonnegative and, after division by \(D\), is at
most \(\sum_{i<n}2^i/m=(2^n-1)/m<1\). Thus it equals \(N_S\). For
\(a'=\sum_{i<n}s_i2^i\), the floor in \eqref{eq:width-words} gives
\[
 0\le a'-mN_S/D
   =\sum_{i<n}s_i\frac{m}{d_i}
             \left(\frac{d_i2^i}{m}-c_i\right)
   <\frac{2^{n+2}n}{3^{4n+10}}<1 .
\]
The ceiling recovers \(a'\), including the empty subset.
\end{proof}

Every selection of zeroes and ones occurs, by the Chinese remainder
theorem. For idempotents \(S,T\) with residues \(s_i,t_i\), the condition
\(D\mid S(1-T)\) is equivalent to \(s_i(1-t_i)=0\) for all \(i\).
Thus \(D,J_n\), together with two idempotents, suffice to check the original
bitwise inclusion relation.

\subsection{Fixed formulas for the two width-dependent integers}

Let \(x=n+2\), \(K=32x^2\) and \(U=x^{20}\). We use the ordered
universe \([U]=\{0,\ldots,U-1\}\), with ternary relations for addition
and multiplication whose results belong to \([U]\). A word indexed by
\([U]\) is represented in the following argument by a predicate on its
bit positions, with position zero least significant.

All \(p_i\) are less than \(K\). Indeed, put \(v=16x^2\). The largest
binomial coefficient in row \(2v\) and the factorial valuation formula give
\[
 2^v\le\frac{4^v}{2v+1}\le \binom{2v}{v}\le(2v)^{\pi(2v)}.
\]
Each summand \(\lfloor 2v/p^j\rfloor-2\lfloor v/p^j\rfloor\) in the
valuation is zero or one, and it vanishes if \(p^j>2v\). Consequently
the entire power of each prime in the binomial coefficient is at most
\(2v\). As \(\log_2 K\le4x\), the display gives
\(\pi(K)\ge 4x>n+1\), and \(K\) itself is even. Also \(e\le5x\), so
\(\log_2D\le en\log_2K\le20x^3\), and \(0\le J_n<D\).
Every \(d_i2^i\) and every individual summand \(c_iD/d_i\) has fewer
than \(U\) bits as well. These estimates justify the bit ranges used below.

\begin{lemma}[Uniform description of the two integers]\label{lem:width-formulas}
There are two fixed first-order formulas with unary strict majority,
\(\varphi_D(j;n)\) and \(\varphi_J(j;n)\), in the finite arithmetic
language just described. On \([U]\) their truth values are the bits at
position \(j\) of \(D\) and \(J_n\), respectively.
\end{lemma}
\begin{proof}
Fix a formula $\Phi(h,l)$ supplied by the iterated-multiplication theorem of Hesse, Allender and Barrington \cite[Sections~2 and 2.3, Cor.~6.3]{hab}. The source vocabulary has order, $\mathrm{BIT}$, a binary input relation $R$, and strict majority over one variable. Write $X_t=\sum_{k<U}2^k[R(t,k)]$. In the two-digit presentation of the output index, the specification on $[U]$ for $U\ge2$ is
\[
 ([U],R)\models\Phi(h,l)
 \quad\Longleftrightarrow\quad
 \text{bit }hU+l\text{ of }\prod_{t<U}X_t\text{ is one}
 \qquad(h,l<U).
\]
The formula is fixed before $U$, $R$, $h$, and $l$ are chosen. Write $\mathrm{BIT}(k,x)$ with the position first. It is first-order definable from the finite addition and multiplication relations \cite[Cor.~6.15]{libkin}. Iterated addition is also definable in first-order logic with majority \cite[proof of Lemma~4.1]{hab}. At each use below, substitute the defining formula for $R$ and rename bound variables to avoid capture.

\begin{enumerate}
\item For \(2<p<K\), primality is expressed by the absence of
      a pair \(u,v>1\) with \(uv=p\). All factors of \(p\) are in the universe.
      Count the odd primes \(q<p\) by summing one-bit indicator words.
      Compare the bits of this sum to those of the numerical parameter
      \(i<n\). This gives a formula selecting exactly \(p=p_i\). Its bits are then obtained from \(\mathrm{BIT}\).
\item For fixed \(i<n\), feed \(p_i\) to the product formula in slots
      \(t<e\) and the multiplicative identity in the remaining slots.
      This gives the bit predicate of \(d_i\). A second product takes
      the factors \(d_t\) in slots \(t<n\), with all other slots equal
      to one. It gives \(D\). Replacing slot \(i\) by one gives \(D/d_i\).
\item Since \(i<n+2\), the \(k\)-th bit of \(c_i\) is the bit of \(d_i\)
      at \(h=k+(n+2-i)\). Express this by quantifying \(h\) in \([U]\). A missing witness for this sum gives a zero bit, as the size bound requires.
      Multiply \(c_i\) by \(D/d_i\) and sum the resulting words in
      slots \(i<n\), with zeroes in the remaining slots. This gives \(J_n\).
\end{enumerate}

For precision about index arity, a generic product of \(U\) words of
\(U\) bits can have \(U^2\) bit positions. Position \(j<U\) is the
two-coordinate output index \((0,j)\) in base \(U\). Every product
passed to a later stage above fits in a single \(U\)-bit word, so its
low-position predicate supplies every bit required by that stage.
The simulation of fixed-length tuple indices on the base universe is
part of the descriptive-complexity formulation in \cite[Section~2.3]{hab}.
The three stages have fixed syntactic depth. All slot, position, and
prime variables are bound in the resulting formulas. Only \(j,n\) are
free.
\end{proof}

Applying Theorem~\ref{thm:unarycompiler} of
Section~\ref{sec:unarycompiler} to these two formulas will certify
\(D,J_n\) by integer equations with total witness length polynomial in
\(U\). Since \(U=(n+2)^{20}\), this is also polynomial in \(n\).

\section{Packing the output of a fixed finite-arithmetic formula}
\label{sec:unarycompiler}

Write $[U]=\{0,\ldots,U-1\}$, where $U\ge1$. The structure on $[U]$
has order and the ternary graphs of ordinary integer addition and
multiplication restricted to $[U]^3$. A unary majority quantifier counts
individual elements and uses a strict majority. We write $[\psi]$ for
the indicator of a statement $\psi$.

\Needspace{10\baselineskip}
\begin{theorem}[Packing theorem]\label{thm:unarycompiler}
Fix a first-order formula $\varphi(j;\mathbf t)$ in this language with
unary majority. Let its numerical parameter tuple have fixed arity. There is a
single existential integer-polynomial graph for the function
\[
 (U,\mathbf t)\longmapsto \sum_{j=0}^{U-1}2^j[\varphi(j;\mathbf t)],
 \qquad \mathbf t\in[U]^{|\mathbf t|}.
\]
An honest evaluation requires at most $(1+U)^{C_\varphi}$ auxiliary
bits for a constant $C_\varphi$. Every satisfying integer assignment
gives the displayed output, with no restriction on the size of that
assignment.
\end{theorem}

The bound is polynomial in the number $U$ of bit positions. The packed output can itself require $U$ bits. In the application $U=(n+2)^{20}$, so this gives a polynomial bound in the native input width $n$. The formula is fixed before $U$ is chosen. In particular, any additional
input relation must have a fixed definition that can be substituted into
the formula. We first represent a truth value by a rational Laurent
polynomial on a grid of roots of unity. A guarded average over one
coordinate counts a quantified variable. After the logical induction,
four grid coordinates implement Fourier inversion with the weights $2^j$. The final step
evaluates all these averages by integer coefficient extraction.

\subsection{Threshold polynomials and their evaluation}

Let $\ell(x)$ be the binary length of a positive integer $x$. Throughout the proof we use
\begin{equation}\label{eq:packing-grid}
 \begin{gathered}
 B=\max(2,U),\qquad J=2B+1,\qquad M=4J(2B+2)^{30},\qquad \beta=M^4,\\
 P=\frac{16^\beta}{\beta\binom{2\beta}{\beta}^{2}},\qquad
 \delta=\frac{1}{64M^4},\qquad
 h_0=100\bigl(J+10\ell(M)+20\bigr),\qquad \varepsilon=2^{-h_0}.
 \end{gathered}
\end{equation}
For $q\ge1$ set $d(q)=1+2^{16}M^8\bigl(q+20\ell(M)+100\bigr)$.
The integer $d(q)$ is odd. The parameter $P$ is rational. To see how
accurately it approximates $\pi$, set
$I_s=\int_0^{\pi/2}\sin^s(t)\,dt$ and
$b_\beta=\binom{2\beta}{\beta}$. The recurrence
$I_s=(s-1)I_{s-2}/s$ gives
\[
 I_{2\beta}=\frac{\pi b_\beta}{2\cdot 4^\beta},\qquad
 I_{2\beta-1}=\frac{4^\beta}{2\beta b_\beta},\qquad
 I_{2\beta+1}=\frac{4^\beta}{(2\beta+1)b_\beta}.
\]
Using $I_{2\beta+1}<I_{2\beta}<I_{2\beta-1}$ yields
\begin{equation}
 1<P/\pi<1+1/(2\beta).
 \label{eq:packing-wallis}
\end{equation}
The integer evaluation of $P$ uses the radix $R=2^{2\beta+1}$.
Every coefficient of $(1+Y)^{2\beta}$ is smaller than $R$.
Thus $b_\beta$ is the least nonnegative residue of
$\lfloor(1+R)^{2\beta}/R^\beta\rfloor$ modulo $R$.
This determines $P$ from $U$ using a fixed number of operations.

\begin{lemma}[Threshold and scalar evaluation]\label{lem:packing-tail}
Put $d=d(q)$, $k=(d+1)/2$, and
\[
 H_q(t)=\sum_{i=k}^d\binom di
        \left(\frac{1+t}{2}\right)^i
        \left(\frac{1-t}{2}\right)^{d-i}.
\]
On $[-1,1]$ the values of $H_q$ belong to $[0,1]$. If
$\delta\le |t|\le1$, then
$|H_q(t)-[t>0]|<2^{-q}$. On all of $\mathbb R$,
$|H_q(t)|\le\max(1,|t|)^d$. Its value at a rational argument is
given exactly by a fixed number of rational operations, integer
powers, divisions with remainder, and roundings.
\end{lemma}
\begin{proof}
For $|t|\le1$ put $p=(1+t)/2$. The polynomial is the probability
of at least $k$ successes in $d$ independent Bernoulli trials of
success probability $p$. For $1/2<p<1$ and $S$ the number of
successes, Markov's inequality applied to
$((1-p)/p)^{S-d/2}$ bounds $\Pr(S\le d/2)$ by
$[2\sqrt{p(1-p)}]^d$. Exchanging successes and failures treats
$p<1/2$, and the endpoints are immediate. The error is at most
$(1-t^2)^{d/2}\le\exp(-d\delta^2/2)<2^{-q}$ on the stated range.
The binomial theorem with absolute values gives the bound
$((|1+t|+|1-t|)/2)^d=\max(1,|t|)^d$ for every real $t$.

For the scalar evaluation write $t=m/s$, $s>0$, and put $a=s+m$,
$b=s-m$, $H=(2+|a|+|b|)^d$, $Z=8H+3$. If
$(b+aY)^d=\sum_i b_iY^i$, then $\sum_i|b_i|\le H$. Consequently
\[
 \left|\frac{(b+aZ)^d}{Z^k}
          -\sum_{i=k}^d b_i Z^{i-k}\right|\le H/Z<1/8 .
\]
Thus rounding $(b+aZ)^d/Z^k$ gives $\sum_{i=k}^d b_iZ^{i-k}$.
Its residue modulo $Z-1$ equals
$\sum_{i=k}^d b_i$ modulo $Z-1$. The centered representative equals
this sum in $\mathbb Z$ since its magnitude is at most $H<(Z-1)/2$.
Dividing by $(2s)^d$ gives $H_q(t)$. The argument allows either sign
for the coefficients, which is needed at later integer evaluation
points.
\end{proof}

\subsection{Representing an integer by two grid points}

Let $z=e^{2\pi i l/M}$, where $l$ ranges over $\mathbb Z/M\mathbb Z$.
Define rational Laurent polynomials
\[
 c(z)=\tfrac12(z+z^{-1}),\qquad
 x(z)=B-\frac{M c(z)}{2P},\qquad
 Y(z)=\frac{(PJ/M)^2-c(z)^2}{4}.
\]
Call $z$ selected if $l=\pm(M/4+j)$ with $-B\le j\le B$.
Its label is $B+j$. Each label from $0$ through $2B$ occurs twice,
and both copies satisfy $c(z)=-\sin(2\pi j/M)$.

\begin{lemma}[Label and window bounds]\label{lem:packing-label}
On the full grid, $|x(z)|<M$ and $M^{-2}\le |Y(z)|\le1$.
The selected points are precisely those with $Y(z)>0$. At these points,
\[
 |x(z)-(B+j)|\le E_0,\qquad E_0=32B^3/M^2+B/\beta .
\]
\end{lemma}
\begin{proof}
The bound on $x$ follows from $|c|\le1$ and $P>\pi>3$. On the
selected arcs use $|\sin t-t|\le |t|^3/6$ and
\eqref{eq:packing-wallis} in
$x=B+M\sin(2\pi j/M)/(2P)$.

Let $h$ be the distance in grid steps to the nearer center
$l=\pm M/4$. Then $0\le h\le M/4$ and
$c(z)^2=\sin^2(2\pi h/M)$ increases with $h$. At $h=B$,
$M^2(4Y)\ge \pi^2(J^2-4B^2)=\pi^2(4B+1)>4$.
At $h=B+1$, use $\sin^2(t)\ge t^2-t^4$ for $|t|\le1$
and $P^2\le\pi^2(1+2/\beta)$ to obtain
\[
 M^2(-4Y)\ge \pi^2(4B+3)
       -\frac{(8(B+1))^4}{M^2}-\frac{2\pi^2J^2}{\beta}>4 .
\]
Indeed $M\ge 2^{10}(B+1)^4$ makes each subtracted term less than one.
Monotonicity gives the sign and the lower bound at every point.
Finally $PJ/M<1$ and $|c|\le1$ give the upper bound.
\end{proof}

\subsection{Logical induction by guarded averaging}

For each subformula $\psi$ we construct a rational Laurent polynomial
in the grid coordinates of its free variables. It has values in
$[0,1]$ on the whole grid. Whenever these coordinates are selected
and their labels lie in $[U]$, its value differs from $[\psi]$ by
at most $\varepsilon$. Numerical parameters are substituted as their
exact integer values. The guard used below also compares a label to
the external integer $U$.

For an equality atom let $A=x-y$, $x+y-z$, or $xy-z$ according to the
relation. Here $x,y,z$ stand for the corresponding label observables
or numerical parameters. For each selected assignment with labels
through $2B$, the difference between $A$ and the corresponding
integer expression is at most $(4B+3)E_0<1/8$. For example a product
contributes at most $4BE_0+E_0^2$ before subtracting the last
observable. Globally $|A|\le2M^2$. Use
\[
 H_{h_0}\!\left(\frac{1/4-A^2}{8M^4}\right)
 \quad\text{for equality},\qquad
 H_{h_0}\!\left(\frac{A+1/2}{8M^4}\right)
 \quad\text{for weak order }A=x-y\ge0.
\]
Each argument lies in $[-1,1]$ on the grid. On a selected assignment
an integer equality gives $|A|\le1/8$, and an inequality of the two
integers gives $|A|\ge7/8$. Thus the equality test has the correct
sign with gap at least $(1/4-1/64)/(8M^4)>\delta$. For order the
unnormalized gap is at least $3/8$. Lemma~\ref{lem:packing-tail}
gives the claimed error.

Negation sends $f$ to $1-f$. For conjunction and disjunction of
$f,g$ apply $H_{h_0}$ respectively to $(f+g-3/2)/4$ and
$(f+g-1/2)/4$. On valid labels the threshold margin before division
by four is at least $1/2-2\varepsilon$. The output error is again at
most $\varepsilon$, independently of the depth already treated.
To quantify a coordinate, first conjoin its child with the guard
$x<U$ using this same rule. At a selected point with label at least
$U$, the guard is at most $\varepsilon$ and the unguarded child
belongs to $[0,1]$. The conjunction therefore has value at most
$\varepsilon$ there, even if the child is being evaluated outside
its logical domain.

Denote the guarded child by $G$ and the coordinate to be quantified by
$z$. For a function on the $m$th roots write
$\operatorname{mean}_{z^m=1}f=m^{-1}\sum_{z^m=1}f(z)$. Form
\begin{equation}
 C=\frac M2\,\underset{z^M=1}{\operatorname{mean}}\,
            H_{h_0}(Y(z))G .
 \label{eq:packing-count}
\end{equation}
Such a mean keeps just the terms whose exponent in $z$ is divisible
by $M$ and then replaces $z$ by $1$, so $C$ has rational Laurent
coefficients in the remaining coordinates. Its grid values lie in
$[0,M/2]$. At valid remaining coordinates, each true label counted by
the quantifier has two selected representatives. At each selected
point the product in \eqref{eq:packing-count} differs from the
intended indicator by at most $2\varepsilon$. Elsewhere the window
is at most $\varepsilon$. Hence $C$ differs from the integer count
by at most $M\varepsilon<1/8$.

For existence and strict majority respectively, use
\[
 H_{h_0}\!\left(\frac{C-1/2}{M+U+2}\right),\qquad
 H_{h_0}\!\left(\frac{C-\lfloor U/2\rfloor-1/2}{M+U+2}\right).
\]
Both arguments lie in $[-1,1]$ globally. On valid assignments they
have the correct sign and magnitude at least
$1/[4(M+U+2)]>\delta$. This proves the induction, with universal
quantification obtained by negating existence. Conjoin the output
with $j<U$ once more and denote the resulting one-coordinate
polynomial by $T_\varphi(z)$. On selected points it approximates the
truth indicator extended by zero to the labels $U,\ldots,2B$.

\subsection{Binary weights from an exact Fourier sum}\label{sec:binary-weights}

To recover the output word, we weight each true label $i$ by $2^i$.
Write $\zeta=\exp(2\pi\mathrm i/J)$. For $0\le i<J$, finite Fourier inversion gives
\begin{equation}\label{eq:weight-identity}
  2^i=\frac1J\sum_{k=-B}^{B}\zeta^{ik}
                 \sum_{b=0}^{J-1}2^b\zeta^{-bk}.
\end{equation}
The phase $\zeta^{ik}$ depends on the product of a label and a frequency.
We represent the balanced remainder of $ik$ by a grid coordinate and
verify it using another coordinate for the quotient.

Use four independent $M$th roots $z,w,u,v$ and put
\[
 b_M=M/J,\qquad y(s)=x(s)-B,\qquad W(s)=H_{h_0}(Y(s)).
\]
At selected points write $i$ for the label of $z$ and $k,h,t$ for the
centered labels of $w,u,v$, respectively. Thus $i\in[0,2B]$ and
$k,h,t\in[-B,B]$ are integers. Define
\begin{align*}
 A_0&=x(z)y(w)-J y(u)-y(v),\\
 L&=H_{h_0}\!\left(\frac{1/4-A_0^2}{8M^4}\right),&
 S&=H_{h_0}\!\left(-\frac{(w-w^{-1})(v-v^{-1})}{16}\right).
\end{align*}
Here $L$ tests the integer equality $ik=Jh+t$. The factor $S$ selects
the same choice of sign in the representations
$w=\exp(\pm2\pi\mathrm i(M/4+k)/M)$ and
$v=\exp(\pm2\pi\mathrm i(M/4+t)/M)$. Put
\begin{equation}\label{eq:fourier-kernel}
 A=T_\varphi(z)W(z)W(w)W(u)W(v)LS\,
     v^{b_M}\sum_{b=0}^{J-1}(2w^{-b_M})^b .
\end{equation}

\begin{lemma}[Fourier extraction of the binary word]\label{lem:fourier-packing}
Writing $\operatorname{mean} A$ for the normalized mean over the four
coordinates, we have
\[
 \left|\frac{M^4}{8J}\operatorname{mean} A
       -\sum_{i=0}^{U-1}2^i[\varphi(i)]\right|<\frac14 .
\]
\end{lemma}
\begin{proof}
First check the two new selectors. On the whole grid
$|y|\le M/(2P)<M/6$, $|x|\le B+M/6<M/4$, and $J\le M/4$.
These bounds give $|A_0|<M^2$, so the argument of $L$ is in $[-1,1]$.
At four selected points,
\[
 |A_0-(ik-Jh-t)|\le (5B+3)E_0<1/8 .
\]
Indeed the product contributes at most $(3B+E_0)E_0$, and the two
linear terms contribute $(J+1)E_0$. The last inequality follows from
$M\ge 2^{10}(B+1)^4$ and $\beta=M^4$.
The equality test from Lemma~\ref{lem:packing-tail} therefore gives
$|L-[ik=Jh+t]|\le\varepsilon$ there. Writing
$w=e^{\mathrm i\theta}$ and $v=e^{\mathrm i\eta}$, the argument of
$S$ is $\sin\theta\sin\eta/4$. It lies in $[-1/4,1/4]$ on the entire
grid. On the selected arcs each sine has magnitude at least
$\cos(2\pi B/M)>1/2$ and has the sign of its arc. Hence $S$
approximates the same-sign indicator to error $\varepsilon$.

Replace the seven factors $T_\varphi$, the four windows, $L$, and
$S$ by their intended indicators on the selected arcs, and declare the
resulting summand zero elsewhere. For each $0\le i<U$ and each
$-B\le k\le B$, division by the odd integer $J$ gives exactly one
$t\in[-B,B]$ and one integer $h$ with $ik=Jh+t$. They obey
$|h|\le(B^2+B)/J\le B$. For a common sign $\sigma\in\{1,-1\}$ of
$w,v$, the $b$th summand of the last two factors in
\eqref{eq:fourier-kernel} is
\[
 2^b\exp\!\left(\frac{2\pi\mathrm i\sigma}{J}(t-bk)\right)
   =2^b\exp\!\left(\frac{2\pi\mathrm i\sigma}{J}k(i-b)\right).
\]
Here $M/(4J)$ is an integer, so the quarter-period offsets drop out.
Summation over $k=-B,\ldots,B$ gives zero unless $b=i$ and gives
$J2^i$ at $b=i$. There are two choices for $\sigma$ and two each for
the copies of $z,u$. Thus the ideal, unnormalized sum is
$8J\sum_{i<U}2^i[\varphi(i)]$.

All seven real factors of the approximate summand lie in $[0,1]$.
At a selected tuple, the error in their product is at most
$7\varepsilon$ by telescoping. Outside the four windows, one window
factor is at most $\varepsilon$ and the ideal summand is zero.
The remaining Laurent factor has magnitude at most $2^J-1$
everywhere. After normalization the error is less than
$7M^4 2^{J-h_0}/(8J)<1/4$ by \eqref{eq:packing-grid}.
\end{proof}

All coefficients in \eqref{eq:fourier-kernel} are rational.
Averaging four times leaves a rational number because each mean retains
precisely the exponents divisible by its period. The final operation is
therefore ordinary rational rounding. The geometric sum has coefficient
norm $2^J-1$ and its exponents have magnitude at most $(J-1)b_M<M$.
The selectors use only $d(h_0)$ as a threshold degree, and all
parameter exponents are polynomial in $1+U$.

\subsection{Exact evaluation of a partial mean}\label{sec:mean-evaluation}

It remains to explain how a fixed system of integer equations computes the rational mean just constructed. The operation that requires care is elimination of one grid coordinate. Enumerating its values would introduce a number of registers depending on $U$.

For a rational Laurent polynomial $E$ in any of the remaining coordinates, choose a triple $(D_E,H_E,G_E)$ satisfying
\[
 D_E\ge1,\qquad P_E=D_EE\in\mathbb Z[\mathbf z^{\pm1}],
 \qquad \|P_E\|_1\le H_E,\qquad
 |\nu_i|\le G_E\quad(\mathbf z^\nu\in\operatorname{supp}P_E).
\]
Here $\|\cdot\|_1$ is the sum of the absolute coefficients. Take $H_E\ge1$. The syntax of the expression determines these bounds without enumerating its coefficients. For a scalar $p/q$ with $q>0$ take $(q,\max(1,|p|),0)$, and for a monomial $\mathbf z^\nu$ take $(1,1,\max_i|\nu_i|)$. If the children have triples $(D_i,H_i,G_i)$, we may use the following recurrences.
\[
\begin{array}{c|ccc}
  &D_E&H_E&G_E\\ \hline
 E_1\mathbin{\pm} E_2&D_1D_2&D_2H_1+D_1H_2&\max(G_1,G_2)\\
 E_1 E_2&D_1D_2&H_1H_2&G_1+G_2\\
 E_1^b\ (b\ge0)&D_1^b&H_1^b&bG_1\\
 H_q(E_1),\ d=d(q)&(2D_1)^d&[2(D_1+H_1)]^d&dG_1 .
\end{array}
\]
The last line follows by expanding the binomial tail with numerator factors $D_1+P_{E_1}$ and $D_1-P_{E_1}$ and using $\sum_j\binom dj=2^d$. Inverting the Laurent coordinates preserves the triple. The geometric sum in the four-coordinate readout has denominator $1$, norm $2^J-1$, and exponent bound $(J-1)M/J$. At a positive rational value of $w$ it is evaluated as $(r^J-1)/(r-1)$ for $r=2w^{-M/J}\ne1$, and as $J$ for $r=1$. Partial means also preserve the triple because orthogonality keeps exactly the terms whose exponent in the eliminated variable is divisible by the period, then combines their coefficients. This can only decrease the coefficient norm.

\begin{lemma}[Extraction of a cyclic mean]\label{lem:mean-extract}
Suppose that $E(z,\mathbf x)$ has triple $(D,H,G)$ and that its scalar evaluator accepts positive rational coordinates. For an integer $m\ge1$ and positive rational $a_i=p_i/q_i$, the scalar
\[
       \underset{z^m=1}{\operatorname{mean}} E(z,\mathbf a)
\]
can be computed with one call to that evaluator, integer arithmetic, integer powers, rounding, and a remainder. The number of operations depends only on the number of remaining coordinates.
\end{lemma}
\begin{proof}
Put $C_0=\prod_i(p_iq_i)^G$ and $H'=H\prod_i\max(p_i,q_i)^{2G}$. Then $L(z)=DC_0E(z,\mathbf a)$ is integral Laurent with $\|L\|_1\le H'$. Indeed the multiplier for a coordinate exponent $\nu_i$ is $p_i^{G+\nu_i}q_i^{G-\nu_i}$, an integer bounded by $\max(p_i,q_i)^{2G}$. Choose $b=m\lceil\max(G,1)/m\rceil$, so $b$ is a positive multiple of $m$ and $b\ge G$. The ordinary polynomial
\[
                 R(z)=z^b L(z)\sum_{h=0}^{2b/m}z^{mh}
\]
has $[z^{2b}]R=\sum_{m\mid t}[z^t]L$. In fact the contributing exponents of $L$ are $b-mh$, which run from $b$ to $-b$ in steps of $m$. The desired mean is consequently $[z^{2b}]R/(DC_0)$.

Let $S=H'(2b+1)$ and $Z=4S+5$. We have $\|R\|_1\le S$. Compute $R(Z)$ by one call to the evaluator of $E$ at $(Z,\mathbf a)$ and use
\[
                    \sum_{h=0}^{2b/m} Z^{mh}
                       =\frac{Z^{2b+m}-1}{Z^m-1}.
\]
Write $R(z)=\sum_t r_tz^t$. In $R(Z)/Z^{2b}$ the terms of degree less than $2b$ have total absolute value at most $S/Z<1/4$. Its nearest integer therefore equals $\sum_{t\ge2b}r_tZ^{t-2b}$. The centered remainder of this integer modulo $Z$ is exactly $r_{2b}$, since $|r_{2b}|\le S<Z/2$. Both conclusions hold for signed coefficients. Dividing by $DC_0$ completes the computation.
\end{proof}

\paragraph{Fixed arity and bit lengths.}
The expression tree has a size depending only on $\varphi$. A power or threshold in this tree is a single operation with a variable exponent or degree. At scalar rational arguments the binomial-tail operation uses the signed radix evaluation given above. For an inverted coordinate the evaluator exchanges its positive numerator and denominator. Lemma~\ref{lem:mean-extract} supplies a scalar evaluation rule for every mean in the tree, including the four means in the final readout and the nested means for quantified subformulas. All tree recursions can thus be unrolled before the input is supplied.

The numerical values $M,\beta,J,h_0,d(h_0)$ are at most $(1+U)^{O(1)}$. The monomial exponent $M/J$ and the exponent bound $(J-1)M/J$ of the geometric sum are at most $M$. The powers and radix evaluations defining $P$ have polynomial bit length since the displayed base for the central binomial extraction has $O(\beta)$ bits and its exponent is $2\beta$. The triple recurrences now give
\[
              G_E+\ell(D_E)+\ell(H_E)\le(1+U)^{O_\varphi(1)}
\]
at every node. In particular this bounds the \emph{value} of the exponent bound $G_E$.

For input coordinates of total numerator and denominator bit length $s$, the proof of Lemma~\ref{lem:mean-extract} gives $\log_2 C_0\le Gs$ and $\log_2 H'\le\log_2 H+2Gs$. The new evaluation coordinate $Z$ therefore has $(1+U+s)^{O_\varphi(1)}$ bits. The numbers $b$ and $2b+m$ are polynomial in $1+U$, since every period used in the construction is $m=M$. The powers used in the extraction have polynomial bit length in $1+U+s$. The same holds for the scalar binomial evaluation, since raising an integer of $t$ bits to a positive power $d$ requires at most $1+dt$ output bits, and the signed radix calculation uses a fixed number of such powers. For rational addition or multiplication the new numerator and denominator lengths are bounded by the sum of the operand lengths plus a constant. A $d$th power multiplies these lengths by at most $d$, up to an additive constant. Thus the same polynomial bound holds when intermediate fractions are left unreduced. Applying these estimates along the fixed tree, starting with no free coordinates at the final mean, preserves a bound $(1+U)^{O_\varphi(1)}$.

Each scalar operation has the exact existential integer graph described in Section~\ref{sec:arithmetic}, with integer powers supplied by Appendix~\ref{sec:exact-power}. On the chosen values, each such graph has auxiliary bit length polynomial in the bit lengths of its arguments and result. There are a fixed number of calls. Conversely, any satisfying assignment evaluates the same rational scalars, by induction on the tree and uniqueness of each represented rational value. The final rounding therefore gives the prescribed packed integer for witnesses of every size. This proves Theorem~\ref{thm:unarycompiler}.

\section{The integer polynomial and its witness bound}\label{sec:arithmetic}
Write $\mathcal G_K(U,n,y)$ for the instance of Theorem~\ref{thm:unarycompiler} obtained from $\varphi_K(j;n)$ in Lemma~\ref{lem:width-formulas}, for $K=D,J$. It asserts that $y$ is the word specified by that formula. These are two fixed graph calls. Give all their auxiliary variables distinct names.

\subsection{A factored specification}
For free integer inputs $a,b$, let $\mathcal S(a,b)$ be the existential system
\begin{align}
 &n\ge1,\quad U=(n+2)^{20},\quad m=2^{n+2},\quad 0\le a,b<2^n,
       \label{eq:assembly-width}\\
 &\mathcal G_D(U,n,D),\qquad \mathcal G_J(U,n,J_n),\qquad D>0,
       \label{eq:assembly-words}\\
 &0\le S,T,N_S,N_T<D,\qquad
       D\mid S(S-1),\quad D\mid T(T-1),\quad D\mid S(1-T),
       \label{eq:assembly-order}\\
 &D\mid SJ_n-N_S,\qquad D\mid TJ_n-N_T,
       \label{eq:assembly-residue}\\
 &(a-1)D<mN_S\le aD,\qquad (b-1)D<mN_T\le bD .
       \label{eq:assembly-ceil}
\end{align}
A chained comparison denotes its component comparisons, and a bound on several symbols applies to each individually. Every symbol other than $a,b$ in this display is existential.

Here are the substitutions defining $\mathcal P$ from $\mathcal S$. They also specify how to interpret scalar evaluations inside the two graph calls.
\begin{enumerate}
\item Use graph equations $z=x+y$ and $z=xy$ for integer gates. Represent a rational scalar by a numerator and a positive denominator. Clear denominators in equalities and comparisons, imposing nonzero divisors for quotients. Where a reduced pair is required for a height, add a B\'ezout equation. For a nonnegative integer $t$, impose $t\ge0$ by $t=u_1^2+u_2^2+u_3^2+u_4^2$. Lagrange's four-square theorem makes this exact over $\ZZ$. Write $x>y$ as $x-y-1\ge0$ and $d\mid t$ as $t=dq$ for $d>0$.
\item To obtain $k=\lfloor p/q\rfloor$ for $q>0$, use $kq\le p<(k+1)q$. For $k=\lceil p/q\rceil$ use $(k-1)q<p\le kq$. For a nearest integer $k$ use $-q\le 2(p-kq)<q$. A centered remainder $r$ modulo $d>0$ is defined by $t-r=dv$ and $-d\le2r<d$. These rules also apply to negative numerators. Absolute values, maxima, and tests for zero use a finite disjunction of ordered cases.
\item Every variable integer exponent is nonnegative. Use Theorem~\ref{thm:power-graph} for $y=g^e$. Its signed-base version uses parity, and a rational power takes the corresponding integer powers of numerator and denominator. Inverses of positive evaluation coordinates implement negative Laurent exponents. For $x>0$, certify $l=\ell(x)$ by $l\ge1$ and $2^{l-1}\le x<2^l$. The power graph in Appendix~\ref{sec:exact-power} itself uses only fixed-degree arithmetic, rational-coordinate tests and a fixed constant $2^{1024}$, so these substitutions terminate.
\item Replace every resulting equation by its polynomial difference. Compile a conjunction of differences $f_i$ as $\sum_i f_i^2$ and a disjunction as $\prod_i f_i$. Rename witnesses apart in different branches. Witnesses in inactive branches can be set to zero. Both rules give the stated logical operation on integer zeros.
\end{enumerate}

Only the syntax of two fixed finite-arithmetic formulas and the fixed graph definitions determine the resulting repetitions and the variable count. The prime list is used in Lemma~\ref{lem:width-formulas} to define bit predicates. The grid points and the real number $\pi$ enter only the proof of the approximation bounds. The graph computes its rational parameter $P$ from $U$ by a binomial-coefficient extraction. Every prime-list bit and every subsequent digit is fixed by an exact graph. Once the formula $\Phi$ in Lemma~\ref{lem:width-formulas} is fixed, these finite substitutions determine a single integer polynomial for all input widths.

\subsection{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Soundness.} Take any integer zero of $\mathcal P$. Its value of $n$ satisfies \eqref{eq:assembly-width}. For that width the two exact graphs in \eqref{eq:assembly-words} force the integers in \eqref{eq:width-words}. Equations \eqref{eq:assembly-residue} and the range restrictions select the least residues. By Lemma~\ref{lem:read} and \eqref{eq:assembly-ceil}, the residues of $S,T$ at the $i$th prime power are precisely the $i$th binary digits of $a,b$. The divisibility $D\mid S(1-T)$ excludes the pair $(1,0)$ in every position. Thus $a\preceq b$. This argument holds for every admitted width, including a width with arbitrarily many leading zeroes, and for witnesses of every size.

\emph{Completeness.} Given $a\preceq b$, take $n_0=\max(1,\ell(a),\ell(b))$. Choose $S,T$ by the Chinese remainder theorem with component residues equal to the native digits. Their representatives in $[0,D)$ satisfy \eqref{eq:assembly-order}. Set $N_S,N_T$ to the two least residues. Lemma~\ref{lem:read} gives both ceiling inequalities, and the packing theorem supplies witnesses for the exact $D,J_{n_0}$.

\emph{Bit length.} We have $n_0\le n$. The modulus has $O((n_0+2)^3)$ bits by Section~\ref{sec:residues}. Every quotient and slack in \eqref{eq:assembly-order}--\eqref{eq:assembly-ceil} can be chosen with $O(1+n_0+\ell(D))$ bits, since these expressions have fixed degree and $J_{n_0},S,T,N_S,N_T<D$. Section~\ref{sec:mean-evaluation} bounds the two graph evaluations, including their powering witnesses, by $(1+U)^{O(1)}$ total bits for $U=(n_0+2)^{20}$. The two native-width powers in \eqref{eq:assembly-width} have $O(n_0+1)$ output bits and polynomial auxiliary cost by Theorem~\ref{thm:power-graph}. A four-square witness for a nonnegative slack $t$ has each coordinate bounded by $\sqrt t$. All other fixed-degree substitutions increase bit lengths by at most a constant factor plus a constant. Summing over the fixed number of registers and increasing $C$ to absorb fixed coefficients gives $(n+2)^C$ in Theorem~\ref{thm:main}(i).
\end{proof}
\paragraph{Comparison of certificate bounds.}
For a fixed tuple arity, the total-length convention gives the same numerical class as the inclusive per-coordinate bound $w_i\le 2^{p(\ell(x))}$ used by Pollett \cite{pollett}. To pass between budgets, first impose the original cutoff within the equation. Exact powers, exact binary lengths and a nonnegative slack express each comparison. The extra witnesses for a tuple satisfying its original budget have polynomial total bit length by Theorem~\ref{thm:power-graph}. Thus a larger budget for the augmented tuple can accommodate the extra witnesses while the equation still enforces the original comparisons. This matters because a false input can have roots beyond the original cutoff.

An admissible certificate and its framed tape have length polynomial in the instance length. Consequently the verifier's polynomial running time on the whole tape also gives a polynomial clock in the instance length on these certificates. A tuple of arity $r$ can be supplied as one binary word of length $2\sum_i\ell(w_i)+r$ and decoded in a single pass.

\subsection{Size of the explicit construction}\label{sec:literal-size}
The polynomial bound in Theorem~\ref{thm:main} allows large fixed exponents. Consider the first extraction in Section~\ref{sec:unarycompiler}. With $R=2^{2\beta+1}$ the binary length of $(1+R)^{2\beta}$ is
\[
    4\beta^2+2\beta+1
    \;\sim\; 2^{266} U^{248}
    \;=\;2^{266}(n+2)^{4960}.
\]
Indeed $0<2\beta\log_2(1+R^{-1})<1$, and $M\sim 2^{33}U^{31}$ in \eqref{eq:packing-grid}. Substitution of $n=1$ into the exact length gives about $3.94\times10^{2446}$ bits for this intermediate integer alone.

The exponent in the packing estimate also depends on the chosen finite formula. In the explicit iterated-product construction, the short-product step uses $d=60$. Put $a=4(2d+2)+9=497$ and $s=8(a+2)^2+10=1{,}992{,}018$. The large-universe construction requires size at least $2^{2^s}$. Each padding step replaces the interpreted universe by its square. Starting at size two, the uniform construction performs $s$ such steps. On a path through the expanded formula, each step adds an existential quantifier and replaces each previous existential by two quantifiers for the two coordinates of a pair. Iteration gives at least $h=2^s-1$ quantifiers on that path.

The literal evaluation of these quantifiers uses nested thresholds. For the unreduced evaluator of Section~\ref{sec:mean-evaluation} the denominator at a threshold is $(2D_1)^{d(q)}$, with $d(q)>U^{248}$. The intervening projections preserve denominators and the products of denominators at arithmetic nodes preserve this lower bound. Along the indicated path the bit count therefore grows at least as $U^{248h}$. A bound $(n+2)^C$ covering these explicit intermediates needs $C\ge4960h>10^{599000}$. This estimate applies to the expanded formula and its specified denominator recurrence. Theorem~\ref{thm:main} leaves open how small an exponent a different representation could attain.

The modular readout can be tested separately. With $D,J_n,2^{n+2}$ supplied, its five-input polynomial uses 17 natural witnesses and admits the bound $17(40(n+2)^3+7)$ on their total bit length. At $a=b=n=1$, \eqref{eq:width-words} gives $D=3^{14}=4{,}782{,}969$, $J_1=597{,}871$, and $2^{n+2}=8$. An explicit zero of this polynomial has total witness length 185 bits. The two-input polynomial of Theorem~\ref{thm:main} additionally certifies the three supplied values.

\appendix

\section{An exact integer power graph}\label{sec:exact-power}

The coefficient extractions in the proof use variable exponents. The
bounded Pell construction of Lipmaa already gives short witnesses for true powers \cite[Thm.~3]{lipmaa03}. Its soundness statement places a length condition on potential witnesses for false inputs. Here a constraint from rational points on an elliptic curve forces the index of the final Pell pair to equal the proposed exponent, for assignments of every length. All logarithms in this appendix have base two unless indicated otherwise.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:power-graph}
There is a fixed integer polynomial $F(g,e,y,\mathbf w)$ such that, for every integer triple $(g,e,y)$, an integer zero in $\mathbf w$ exists exactly when $g,e,y\ge0$ and $y=g^e$, with $0^0=1$. For each triple in this relation there is a witnessing tuple of total bit length $O((1+\log(2+g+e+y))^4)$. The bound includes the size of the proposed output $y$.
\end{theorem}

The proof uses an integer $H_*$ with two properties. Its logarithm
must be large enough to accommodate the intended Pell solution and
small enough to exclude every larger candidate index. We construct
the inequalities defining $H_*$ before introducing the Pell equations.

\subsection{A size bound from consecutive rational points}

Use $E\colon y^2+y=x^3-x$ and $P=(0,0)$. Its rational points form
the infinite cyclic group generated by $P$ \cite{cremona,curve}. For an affine
point $Q$ with $x(Q)=u/v$ in lowest terms and $v>0$, put
$H(Q)=\max(|u|,v)$. Put $H(O)=1$ and $h(Q)=\log H(Q)$.

\begin{lemma}\label{lem:power-height}
For each integer $V\ge2^{1024}$ there exists $Q\in E(\mathbb Q)$ such that
\begin{equation}\label{eq:power-adjacent}
          V H(Q)\le H(Q+P)\le V^2 H(Q).
\end{equation}
Every such $Q$ satisfies
$\tfrac12(\log V)^2\le h(Q)\le45(\log V)^2$.
\end{lemma}
\begin{proof}
The duplication formula gives $x(2Q)=F/G$, where
\[
 F=u^4+2u^2v^2-2uv^3+v^4,\qquad
 G=4u^3v-4uv^3+v^4.
\]
A finite rational $Q$ has $G\ne0$, since $E(\mathbb Q)$ has no
nonzero point of order two. Completing the square gives
$F=u^4+2(uv-v^2/2)^2+v^4/2$, and
$\max(|F|,|G|)\le9H(Q)^4$. For the common divisor, write
$f(X)=X^4+2X^2-2X+1$ and $d(X)=4X^3-4X+1$. Direct multiplication gives
\[
 (64-48X^2)f(X)+(12X^3+20X-27)d(X)=37.
\]
Substitute $X=u/v$ and multiply by $v^7$. Since $\gcd(F,v)=1$,
the resulting identity shows $\gcd(F,G)\mid37$. Thus
$H(Q)^4/74\le H(2Q)\le9H(Q)^4$, and in particular
$|h(2Q)-4h(Q)|\le12$. The latter bound also holds at $O$.

The limit $b(Q)=\lim_{k\to\infty}4^{-k}h(2^kQ)$ exists and differs
from $h(Q)$ by at most $\sum_{k\ge1}12/4^k=4$. In Silverman's natural-log normalization, the even function $x$ has degree two, so $b(Q)=2\widehat h(Q)/\ln 2$. Quadraticity therefore gives $b(jP)=j^2 b(P)$ \cite[Chap.~VIII, Section~9, Thm.~9.3(b)]{silverman}.
Write $\alpha=b(P)$. Four applications of the duplication formula
give the reduced $x$-coordinates
\[
 x(2P)=1,\quad x(4P)=2,\quad x(8P)=21/25,\quad
 x(16P)=480106/4225.
\]
Since $18<h(16P)<19$ and $|h(16P)-256\alpha|\le4$, we have
$1/20<\alpha<1/10$.

Put $L=\log V$. Every $Q$ has the form $jP$ for an integer $j$, and
\[
 |h((j+1)P)-h(jP)-\alpha(2j+1)|\le8.
\]
Taking $j$ nearest to $(3L/(2\alpha)-1)/2$ places the height difference
within $8+\alpha<L/2$ of $3L/2$. This proves existence. Conversely,
\eqref{eq:power-adjacent} implies
$(L-9)/(2\alpha)\le j\le(L+4)/\alpha$. In particular $j>0$. Therefore
\[
 \frac{(L-9)^2}{4\alpha}-4\le h(Q)
             \le \frac{(L+4)^2}{\alpha}+4 .
\]
The bounds on $\alpha$ and $L\ge1024$ imply both stated estimates.
\end{proof}

Apply the lemma first to $V$ and then to $H(Q)$ from the first
application. The latter is at least $2^{1024}$. Let $H_*$ denote the
height $H$ of the point from the second application. These two
constraints admit a witness for every allowable $V$, and every
witness satisfies
\begin{equation}\label{eq:power-window}
  2L^3 < L^4/8\le \log H_*\le 45^3L^4 < 2^L=V.
\end{equation}
For the rightmost inequality, $2^L/L^4$ is increasing for $L\ge1024$
and $45^3\cdot1024^4<2^{57}$.

We specify how to impose \eqref{eq:power-adjacent} with integer
variables. Each affine coordinate is a reduced fraction with positive
denominator. A B\'ezout equation enforces coprimality. A separate flag
represents $O$. Heights use absolute value and maximum, both finite
cases. For $Q=(x,y)$ with $x\ne0$, introduce $\lambda=y/x$. Then
$Q+P=(x',y')$ with $x'=\lambda^2-x$ and $y'=-1-\lambda x'$.
The three other cases are $O+P=P$, $P+P=(1,0)$, and $(0,-1)+P=O$.
These exhaust the possibilities since $x=0$ forces $y=0$ or $-1$.
The equation of $E$, these addition equations, and
\eqref{eq:power-adjacent} use a fixed number of operations on the
integer coordinates. Their sizes are controlled by $h$. In particular
\[
      (2y+1)^2=(4u^3-4uv^2+v^3)/v^3 .
\]
The reduced numerator and denominator of the right hand side have
magnitude at most $9H(Q)^3$. The reduced coordinates of $y$ consequently
have $O(1+h(Q))$ bits. The same argument applies to $Q+P$. In both
applications of the lemma, all coordinate numerators, denominators,
B\'ezout coefficients, and comparison slacks may thus be chosen with
$O(L^4)$ bits. The real logarithms occur only in this size estimate.

\subsection{Selecting the exponent with two Pell equations}

For an integer $C\ge4$ call a pair of integers $(s,t)$ admissible at
$C$ if $0\le s<t$ and $s^2-Cst+t^2=1$. Write
$U_0=0$, $U_1=1$, $U_{j+2}=CU_{j+1}-U_j$, with the dependence
on $C$ understood. Every admissible pair equals $(U_j,U_{j+1})$
for some $j\ge0$. Indeed, if $s>0$, the preceding pair is
$(Cs-t,s)$ with $Cs-t=(s^2-1)/t$ an integer in $[0,s)$.
The same quadratic expression has value one on the preceding pair.
Descent ends at $(0,1)$. Conversely, the recurrence preserves the
equation and strict increase. Two bounds we will use are
\begin{equation}\label{eq:power-recurrence}
 U_j\equiv j\pmod{C-2},\qquad
 (C-1)^j\le U_{j+1}\le C^j .
\end{equation}
The congruence follows by reducing the recurrence modulo $C-2$. The
inequalities follow from
$(C-1)U_{j+1}\le U_{j+2}\le C U_{j+1}$.

\begin{proof}[Proof of Theorem~\ref{thm:power-graph}]
Impose $g,e,y\ge0$ in all branches. First take $g\ge2$. Set
$T=g+e+y+2^{1024}$, $c=T+5$, and use $V=T$ in the two height
constraints producing $H_*$. The following are all the remaining
conditions on the graph.
\begin{enumerate}
\item Choose $(s_0,t_0)$ admissible at $c$ with
      $s_0\equiv e\pmod{c-2}$. Define
      $A=t_0+g^2+y+T+10$ and $m=Ag-g^2-1$.
\item Choose $(s,t)$ admissible at $A$ and require
\[
   s\equiv e\pmod{A-2},\qquad
   y\equiv t+(g-A)s\pmod m,\qquad t\le H_* .
\]
\end{enumerate}

For soundness, \eqref{eq:power-recurrence} implies that the first
index is congruent to $e$ modulo $c-2$ and hence is at least $e$.
It follows that $t_0\ge(c-1)^e\ge g^e$. Further,
$m\ge2A-g^2-1>A>\max(t_0,y)$.
If the second index is $j$, then $j\equiv e\pmod{A-2}$ with
$0\le e<A-2$. If $j\ne e$ we have $j\ge A-2>T$, so that
$\log t\ge j\log(A-1)>T$. This contradicts \eqref{eq:power-window}.
Hence $j=e$. At coefficient $A$ the sequence
$R_j=U_{j+1}+(g-A)U_j$ starts with $1,g$ and follows the same
second-order recurrence as $U_j$. Since $g^2\equiv Ag-1\pmod m$,
induction gives $R_j\equiv g^j\pmod m$. Thus $y\equiv g^e\pmod m$.
Both sides belong to $[0,m)$, and equality follows.

For completeness take $y=g^e$ and use index $e$ in each pair.
With $L=\log T$ we have $e\le L$ and
$\log t_0\le e\log(T+5)\le L(L+1)$. Each of the five positive
summands defining $A$ is at most $2^{L(L+1)}$. Therefore
$\log A\le L^2+L+3$ and $\log t\le e\log A<2L^3$.
Every admissible $H_*$ thus accepts the intended pair. The congruences
hold by \eqref{eq:power-recurrence} and the identity for $R_j$.
All Pell variables, congruence quotients, and fixed-degree
intermediate results can be chosen with $O(L^4)$ bits, including the
height variables and the slack $H_*-t$.

For $g=1$ impose $y=1$. For $g=0$ use the cases $(e=0,y=1)$ and
$(e>0,y=0)$. Nonnegativity, divisibility, and all the finite
alternatives above compile by the rules of Section~\ref{sec:arithmetic}.
The number of variables is fixed and four-square witnesses for a
nonnegative slack have bit length bounded by that of the slack plus one.
This gives the claimed total bound. For use with signed integer bases
the same graph applies to the magnitude, with one parity test on $e$
to determine the sign of the output.
\end{proof}

\clearpage
\section{Lean formalization}\label{sec:lean}
The \href{https://github.com/tteg33/math/tree/main/complexity_theory/D_NP/lean/DiophantineNP}{Lean sources and build instructions}
are available in the public repository \texttt{tteg33/math}. The development uses Lean~4.24.0 and
mathlib revision \texttt{f897ebcf72cd}. All declaration names below are
relative to the namespace \texttt{DiophantineNP}.

\paragraph{Statements.}
\texttt{Statement.lean} defines \texttt{NativeVerifier}, with the polynomial and number of witness slots quantified before the input width. \texttt{Classes.lean} defines the two classes on subsets of $\mathbb N$. The file \texttt{HABVerified.lean} contains the closed theorems
\begin{center}
\begin{tabular}{@{}ll@{}}
\texttt{nativeVerifier} & Theorem~\ref{thm:main}, including soundness for every integer root.\\[2pt]
\texttt{classEquality} & Corollary~\ref{cor:classes} with a total witness-bit bound.\\[2pt]
\texttt{classEquality\_powerCutoff} & The same equality with inclusive per-coordinate cutoffs.
\end{tabular}
\end{center}

\paragraph{Proof dependencies.}
The theorem \texttt{HAB.corollary63} constructs the division and iterated-product formulas of Hesse, Allender and Barrington \cite{hab}. For the product, two indices address the $U^2$ output bits for $U$ words of $U$ bits. The formulas use order, bit access, the input relation and unary strict majority. The iterated-product result supplies the width formulas of Lemma~\ref{lem:width-formulas}. For Appendix~\ref{sec:exact-power}, \texttt{CubicDescent.lean} contains \texttt{Curve37.rank\_one}, and \texttt{PowerPolynomial.lean} gives the integer-power verifier. The explicit padding construction in Section~\ref{sec:literal-size} appears in \texttt{HABPolylogProduct.lean} and \texttt{HABShortLift.lean}. The 185-bit example is checked in \texttt{review/WidthOne.lean}.

\paragraph{Machine and certificate conventions.}
The class-equality proof compiles as many bit masks as the fixed machine requires. The table equivalence and its witness bound appear in \texttt{TraceChecker.lean}. The forward transfer from a verifier to an equation appears in \texttt{RegisterNativeTrace.lean} and \texttt{NativeComplexity.lean}. The converse uses the polynomial evaluator in \texttt{VerifiedCompilers.lean}. The correction to the printed halving mask appears in \texttt{JMTableau.lean}. The exact single-mask normal form of \cite[eq.~(53)]{jm} is a premise of a separate, conditional result. The direct proof of \texttt{classEquality} uses the finite family of masks.

\texttt{CoordinateClass.lean} compares the different witness cutoffs. The clocked characterization of the deterministic finite-alphabet verifier is in \texttt{ClockedVerifier.lean}. For a raw binary certificate $s$, the scanner in \texttt{review/CertificateTransducer.lean} checks its format and emits the framed fields in at most $|s|+1$ steps. Its final theorems combine this bound with the verifier clock. The development stops at this verifier characterization. A direct implementation on a single nondeterministic tape with arbitrary string inputs lies outside its scope.

\paragraph{Verification record.}
The repository's \href{https://github.com/tteg33/math/blob/main/complexity_theory/D_NP/lean/DiophantineNP/VERIFICATION.txt}{verification record}
documents a clean rebuild of the project on 27 November 2026 using the pinned dependency cache. The recorded kernel replay checked 10,213 safe, total project declarations, including all 7,145 theorems. The axiom audit reported \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Reproduction commands and the project-level replay log accompany that record.

\section*{Disclosure of AI use}
OpenAI's GPT-6.2 Astra~\cite{astra} was used to survey the relevant literature and revise the exposition.
It supplied a counterexample to the implication from (49) to (50) in the halving construction of Jones and Matiyasevich~\cite[Section~5, p.~827]{jm},
suggested the modular idempotent argument in Section~\ref{sec:residues}, and formalized the proof in Lean~4 as described in Appendix~\ref{sec:lean}.

\end{document}